\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Six affine subsequences of the Manto--McMahon sequence A400113}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
An empirical observation for OEIS A400113 places the ratio of a term to
its index between $1/6$ and $7/3$ from index 10 onward. We give a closed
form on each residue class modulo six. The observation follows, and the
limiting lower and upper ratios are exactly $1/3$ and $7/3$.
We also characterize which indices can be the first meeting with the
trajectory of a larger seed. A finite certificate proves that every
positive seed through $2^{1000}$ has joined the trajectory by index 115224.
\end{abstract}
Start at $b_1=1$. For $n\ge2$, set $b_n=b_{n-1}+n$ if $b_{n-1}$ is odd,
and $b_n=\lfloor |b_{n-1}-n|/2\rfloor$ otherwise.
Manto and McMahon give this recurrence and report the numerical bounds
in their sequence entry~\cite{oeis}.
\begin{theorem}
For integers $k\ge0$ the six successive values beginning at index $6k+6$ are
\[
 (2k,\;2k+3,\;8k+11,\;14k+20,\;4k+5,\;10k+16).
\]
\end{theorem}
\begin{proof}
The initial terms are $1,3,6,1,6,0$. Suppose $b_{6k+6}=2k$.
The next even-value update gives $\lfloor(4k+7)/2\rfloor=2k+3$.
The two odd values that follow give successive additions of $6k+8$ and
$6k+9$. The resulting value is $14k+20$, so the next half-difference
is $(8k+10)/2=4k+5$. Adding $6k+11$ gives $10k+16$.
The final half-difference is $(4k+4)/2=2k+2$, the initial value of
the next block. This proves the formula by induction.
\end{proof}
For $n\ge6$ the formulas give $n-6\le3b_n$ and $3b_n+3\le7n$.
Equality occurs on the lower line at every $n=6k+6$ and on the upper
line at every $n=6k+9$. Dividing by $3n$ proves both limiting ratios.
For $n\ge12$ the lower line gives $b_n/n\ge1/6$. Direct evaluation
supplies indices 7 through 11, while $b_6=0$. Thus 7 is the earliest
index from which the reported pair of bounds always holds.

\newpage
\section*{First meetings with other seeds}
A trajectory first meets the original one at $N$ if the two values
agree at $N$ and differ at every earlier positive index.
\begin{theorem}
For every $N\ge12$, some integer seed larger than 1 first meets the
original trajectory at $N$ if and only if $N\not\equiv4\pmod6$.
\end{theorem}
\begin{proof}
At an update ending at index $i$, a target $y$ always has the even
predecessor $P(i,y)=i+2y+(i\bmod2)$. Its other possible even predecessor
is $i-2y-(i\bmod2)$ when nonnegative. Its possible odd predecessor is
$y-i$ when positive and odd. These exhaust the cases of the defining rule.

It suffices to determine when $b_N$ has a predecessor different from
$b_{N-1}$. Given a different predecessor, repeatedly take the even
predecessor $P$ backwards to index 1. At the step ending at index 2
the construction gives a seed of at least 2. Determinism excludes an
earlier meeting because the trajectories differ at $N-1$.

Write $N=6k+12+r$ with $0\le r<6$. If $r=0$, the alternative even
predecessor is $2k+8$, distinct from $b_{N-1}=10k+16$. For $r=1,2,3,5$
the alternative $P(N,b_N)$ differs from $b_{N-1}$ by the six formulas.
For $r=4$, $N=6k+16$ and $b_N=4k+9<N$. The smaller even candidate
is negative and the larger one is $14k+34=b_{N-1}$. Thus a first
meeting at this index is impossible.
\end{proof}
In particular, first meetings of larger seeds occur arbitrarily late.
The assertion that \emph{every} larger seed eventually meets the
original trajectory remains a separate question in the OEIS entry.

\begin{theorem}
Fix any seed $v$, modulus $2^k$, residue $r$ and threshold $T$.
Some seed $s>T$ in the progression $r+2^k q$ joins the orbit of $v$.
\end{theorem}
\begin{proof}
At any starting index a tail of this progression maps after at most
$3k$ updates onto consecutive values $b,b+1,\ldots$. To prove this,
take the tail sufficiently far out that its smallest value exceeds the
next three indices. Until the first even-value update all additions
preserve an even shift $2z$. An even value occurs within three updates,
and its half-difference turns the shift into $z$. Induction on $k$,
discarding a finite initial part at each stage as needed, gives the claim.
More precisely the parameter at the start is $q=q_0+i$ and the output
is $b+i$ for every $i\ge0$.

Choose a remote index $M$ on the orbit of $v$. Its even predecessor
under $P$ is at least $M$. Each further backwards lift under $P$ can
only increase the value. The lifted value at the end of the progression's
prefix therefore lies arbitrarily far out in the tail $b+i$. Taking
the corresponding initial parameter gives $s>T$ and a meeting at $M$.
\end{proof}
Consequently every binary residue class contains arbitrarily large
seeds that merge with seed 1. If any orbit avoids seed 1 forever,
each of those same classes also contains arbitrarily large seeds that
join the avoiding orbit.

\newpage
\section*{A verified range of seeds and a criterion for all seeds}
Let $x_s(n)$ be the term at index $n$ from seed $s$. For every $j\ge0$,
\[
x_s(3j+1)\le\left\lfloor s/2^j\right\rfloor+6(3j+1).
\]
To see this, any block of three updates contains an even-value
half-difference, since successive increments cannot both be even.
If a block starts with $x$ at index $n$, its output is at most
$x/2+3(n+3)$. This follows by substitution, or by bounding an addition
by $x+(n+3)$ and a half-difference by $(x+(n+3))/2$.
Induction on blocks gives the displayed estimate.

\begin{theorem}
All positive seeds $s\le2^{1000}$ have the same value $38406$ at index
115224, and follow the original sequence thereafter.
\end{theorem}
\begin{proof}
At index 3001 the estimate puts each of these trajectories in
$[0,18007]$. The finite certificate advances every integer in this
interval under the defining recurrence. The numbers of distinct states
at indices $3017$, $3201$, $8001$ and $13001$ are respectively
$2090$, $208$, $7$ and $4$. At index $115224$ the only remaining
value is $38406$, which also follows from the closed form at
$115224=6\cdot19203+6$.

The checker partitions the starting interval and encodes subsequent sets
as binary search trees of intervals. Lean checks by kernel evaluation
that each member of each tree maps into the next tree at its specified
index. The resulting inclusions suffice for the singleton conclusion.
Determinism gives agreement at every later index.
\end{proof}

For a criterion without a seed bound, call $j$ successful if all values
$0,\ldots,6(3j+1)+1$ at index $3j+1$ reach the original sequence by
some common later index (allowing the starting index itself).
Every larger seed merges if and only if there are arbitrarily large
successful $j$. In one direction take $2^j\ge s$ and use the displayed
estimate. In the other direction lift each possible value to an initial
seed larger than 1 using the even predecessor $P$ from Theorem~2,
with $j\ge1$. The maximum of the finitely many meeting indices and the
starting index is a common deadline. The certificate establishes success
at $j=1000$. Unbounded success remains open here.

\paragraph{Verification.}
Lean 4.36.0 checks the six formulas, inequalities and equality families.
It also checks both directions of the first-meeting theorem. A separate
Python replay checks one million terms and tests all first-meeting
classifications from index 12 through 150. OpenAI Codex assisted with
the search, proofs, formalization and writing.


\begin{thebibliography}{1}
\bibitem{oeis} V.~Manto and J.~C.~McMahon, \emph{OEIS A400113} (2026).
\url{https://oeis.org/A400113}.
\end{thebibliography}
\end{document}